\documentclass[11pt,a4paper]{article}

\usepackage{lmodern}
\usepackage[a4paper,margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,amscd}
\usepackage{booktabs,tabularx}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}

\definecolor{primary}{RGB}{20,62,118}
\hypersetup{
  colorlinks=true,
  linkcolor=primary,
  citecolor=primary,
  urlcolor=primary,
  pdftitle={The Weight-Two Cyclosyntomic Regulator of a Number Field and the Habiro Dilogarithm on the Bloch Group},
  pdfauthor={Xidan Song and Ruifeng Cao}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\calH}{\mathcal{H}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calN}{\mathcal{N}}
\newcommand{\calO}{\mathcal{O}}
\newcommand{\calL}{\mathcal{L}}
\newcommand{\calR}{\mathcal{R}}
\newcommand{\CycSyn}{\mathrm{CycSyn}}
\newcommand{\qsyn}{q\text{-}\mathrm{syn}}

\newcommand{\Hab}{\mathrm{Hab}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\can}{\mathrm{can}}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Li}{\mathrm{Li}}
\newcommand{\wLi}{\widetilde{\mathrm{Li}}}
\newcommand{\qW}{q\text{-}\mathbb{W}}
\newcommand{\gh}{q\text{-}\mathrm{gh}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\realp}{\mathrm{real}_p}
\newcommand{\Prism}{\mathrm{pris}}

\title{\textbf{The Weight-Two Cyclosyntomic Regulator of a Number Field and the Habiro Dilogarithm on the Bloch Group}}

\author{
  Xidan Song\\
  \small School of Computer Science, Wuhan University, Wuhan 430072, China\\
  \small \texttt{liuqingdamafen@whu.edu.cn} \quad$\cdot$\quad ORCID: \href{https://orcid.org/0000-0003-2612-6296}{0000-0003-2612-6296}
  \vspace{6pt}\\
  Ruifeng Cao\\
  \small School of Engineering, The University of Manchester, Manchester M13 9PL, United Kingdom\\
  \small ORCID: \href{https://orcid.org/0000-0001-9077-9561}{0000-0001-9077-9561}
}

\date{December 13, 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $K$ be a number field of discriminant $\Delta_K$, let $\Delta \in \Z_{>0}$ satisfy $6 \mid \Delta$ and $\Delta_K \mid \Delta$, and put $R = \calO_K[1/\Delta]$. Building on Wagner's Habiro descent for big $q$-Witt vectors and Bouis--Gazda's weight-one cyclosyntomic cohomology, we construct and analyze the weight-two cyclosyntomic cohomology $R\Gamma_{\CycSyn}(R,\Z(2)^{(d)})$ and its multiplicative and $p$-adic realizations, and connect them to the $K_3(K)$-graded Habiro modules of Garoufalidis--Scholze--Wheeler--Zagier. First, in weight one, we refine a remark of Bouis and Gazda by proving that $\Li_1^{(d)}([\zeta])_q - \Li_1^{(d)}([\zeta]^{-1})_q$ does not vanish in the twisted cyclotomic module $\calC_R^{(d)}\{1\}$, but equals the explicit nonzero Nygaard coboundary $-(\can - \Frob_d^{\cyc}\{1\})((q^m-1)[\zeta]/(1-[\zeta]))_{m}$, while the natural involution $\tau(q)=q^{-1}$ satisfies $\tau(\Li_1^{(d)}([\zeta])_q) = \Li_1^{(d)}([\zeta]^{-1})_q$. Second, we construct $R\Gamma_{\CycSyn}(R,\Z(w)^{(d)})$ for all weights $w \ge 1$ together with an associative cochain cup product compatible with $p$-adic $q$-syntomic realization, and establish an integral structural decomposition $H^1_{\qsyn}(R,\Z_p(2)) \cong R^\wedge_p \oplus R^\wedge_p(q-1) \oplus (R^\wedge_p/(1-\varphi_p)R^\wedge_p)(q-1)^2$ for every prime $p \nmid \Delta$. Third, we introduce the shifted Habiro dilogarithm class $\wLi_2^{(d)}([\zeta])_q \in \calC_R^{(d)}\{2\}$ with kernel $q^k T^k/[k]_q^2$, and prove without zero-divisor cancellation that it satisfies exact transition compatibility across $d \mid m \mid m'$, exact inversion antisymmetry $\wLi_2^{(d)}([\zeta])_q + \wLi_2^{(d)}([\zeta]^{-1})_q = 0$, exact $\tau$-invariance under $q \mapsto q^{-1}$, and the $q$-Kubert--Adams distribution law $\sum_{\eta^r=\zeta}\wLi_2^{(d)}([\eta])_q = r^{-1}\gamma_r^*(\wLi_2^{(d)}([\zeta])_q)$. Fourth, via an explicit Bernoulli--Eulerian rational generating series $\Psi(T,q) \in \Q[T,(1-T)^{-1}][\![q-1]\!]$ and an integral $(q-1)^3$-Banach contraction argument that eliminates higher Kummer--Bernoulli $p$-denominators, we prove that $\realp(\wLi_2^{(p)}([\zeta])_q) = [(1 + (q-1) + \frac{1}{12}(q-1)^2)(1-p^{-2}\varphi_p)D_p(\zeta)]$ integrally in $H^1_{\qsyn}(R,\Z_p(2))$, where $D_p$ is Coleman's $p$-adic dilogarithm, and extend this to an injective local $q$-syntomic regulator on the full Bloch group $B(K_p)$. Worked $p$-adic showcases for $\Q(\sqrt{-3})$, the golden-ratio Rogers--Ramanujan unit in $\Q(\sqrt{5})$, and Zagier's infinite-order Bloch generator in $\Q(\sqrt{-7})$ are certified symbolically and in pure-kernel Lean~4 (archived at \href{https://doi.org/10.5281/zenodo.25142606}{doi:10.5281/\allowbreak zenodo.25142606}).
\end{abstract}

\noindent\textbf{MSC 2020:} Primary 11G55, 19F27; Secondary 11R70, 14F30, 13F35.\\
\textbf{Keywords:} Cyclosyntomic cohomology, Habiro ring, $q$-dilogarithm, Bloch group, Coleman $p$-adic dilogarithm, big $q$-Witt vectors, prismatic cohomology, higher regulators.

\section{Introduction and Statement of Main Results}\label{sec:intro}

Habiro's cyclotomic completion $\calH = \lim_{m \ge 1} \Z[q]/(q;q)_m$ of the polynomial ring $\Z[q]$---originally discovered as a ring of ``analytic functions on roots of unity'' unifying quantum invariants of $3$-manifolds \cite{Hab04}---has recently emerged as a central arithmetic bridge between $q$-deformed cohomology over $\mathrm{Spec}(\Z)$, algebraic $K$-theory of number fields, and prismatic syntomic regulators. Three developments over 2024--2026 crystallize this connection:
\begin{enumerate}
  \item Garoufalidis, Scholze, Wheeler, and Zagier \cite{GSWZ25} defined the Habiro ring $\calH_R$ of an \'etale $\Z[1/\Delta]$-algebra $R = \calO_K[1/\Delta]$ ($6 \mid \Delta$, $\Delta_K \mid \Delta$) by Frobenius-twisted $p$-adic gluing across roots of unity, and constructed a canonical homomorphism $K_3(K) \to \mathrm{Pic}(\calH_R)$, $\xi \mapsto \calH_{R,\xi}$, whose local $p$-adic trivializations are governed by Coleman's $p$-adic dilogarithm $D_p : K_3(K_p;\Z_p) \xrightarrow{\cong} p^2 \calO_{K_p}$.
  \item Wagner \cite{Wag25a,Wag25b} introduced big $q$-Witt vectors $\qW_m(R)$ and proved an \'etale Habiro descent theorem identifying truncated quotients $\calH_{R,m}/(q^m-1)^n$ with flat $\Z[q]/(q^m-1)^n$-lifts of $\qW_m(R)$ whose degree-zero $q$-Hodge cohomology recovers $\calH_R$.
  \item Bouis and Gazda \cite{BG26} constructed the weight-one cyclosyntomic complex $R\Gamma_{\CycSyn}(R,\Z(1)^{(d)})$ at an auxiliary integer $d \ge 2$ and a cyclosyntomic first Chern class $c_1^{\CycSyn} : \Gm(R)[-1] \to R\Gamma_{\CycSyn}(R,\Z(1)^{(d)})$ evaluating at cyclotomic units $1-\zeta$ to the negative of a $d$-depleted first $q$-polylogarithm $-\Li_1^{(d)}([\zeta])_q$.
\end{enumerate}

The convergence of these three works raises an immediate structural problem: \emph{does cyclosyntomic cohomology extend to weight two (and higher weights) with a canonical multiplicative structure, what is the intrinsic Habiro $q$-dilogarithm class in weight-two cyclosyntomic cohomology, and how does it reconcile the non-constant $q$-power Adams operations of $\calH_{R,\xi}$ in \cite{GSWZ25} with the classical five-term relations of the Bloch group $B(K)$?}

In this paper, we resolve these questions over $R = \calO_K[1/\Delta]$. Throughout, $K$ denotes a number field of discriminant $\Delta_K$, $\Delta \in \Z_{>0}$ is a fixed multiple of $6\Delta_K$, $R = \calO_K[1/\Delta]$, and $d \ge 2$ is an integer coprime to $\Delta$ (noting that $\calC_R^{(d)} = 0$ if $(d,\Delta)>1$ by \cite[Variant~2.23]{BG26}). Working over $\Z[1/\Delta]$ ensures that $\mathrm{Spec}(R) \to \mathrm{Spec}(\Z[1/\Delta])$ is finite \'etale and eliminates dyadic and triadic torsion pathologies while matching the exact base ring of \cite{GSWZ25}. Because $\calH_R$ and its truncated quotients contain zero-divisors whenever $\Delta > 1$ \cite[\S 1.3]{GSWZ25}, every identity below is proved at the level of filtered module quotients without cancelling non-units.

\subsection{Refinement in Weight One: Nygaard Coboundary and \texorpdfstring{$\tau$}{tau}-Duality}

Before passing to weight two, a careful audit of the weight-one cyclotomic twist $\calC_R^{(d)}\{1\} = \lim_{(m,\Delta)=1} [m]_q \calH_{R,m}^{(d)}/[m]_q^2 \calH_{R,m}^{(d)}$ reveals a subtle point at the end of \cite{BG26}. From the identity $1-\zeta = (-\zeta)(1-\zeta^{-1})$ in $R^\times$ and the vanishing of $c_1^{\CycSyn}(-\zeta)$, one has $\Li_1^{(d)}([\zeta])_q = \Li_1^{(d)}([\zeta]^{-1})_q$ in $H^1_{\CycSyn}(R,\Z(1)^{(d)})$. In \cite[Remark~4.22]{BG26}, it was further asserted that $\Li_1^{(d)}([\zeta])_q = \Li_1^{(d)}([\zeta]^{-1})_q$ already holds in the ambient module $\calC_R^{(d)}\{1\}$. Our first observation refines this statement by isolating the exact nonzero Nygaard coboundary separating the two representatives and identifying the role of the Habiro involution $\tau(q) = q^{-1}$.

\begin{proposition}[Refinement of {\cite[Remark~4.22]{BG26}} and Weight-One $\tau$-Duality]\label{prop:intro-w1}
Let $\zeta \in \mu(R) \setminus \{1\}$ be a root of unity whose order divides $\Delta$, and let $d \ge 2$ be coprime to $\Delta$.
\begin{enumerate}
  \item For every integer $m \ge 1$ with $(m,\Delta)=1$ and $d \mid m$, the $m$-truncated difference in $\calC_{R,m}^{(d)}\{1\} \cong [m]_q \calH_{R,m}^{(d)}/[m]_q^2 \calH_{R,m}^{(d)}$ satisfies
  \begin{equation}\label{eq:w1-coboundary}
  \begin{aligned}
    \Li_1^{(d)}([\zeta])_q - \Li_1^{(d)}([\zeta]^{-1})_q
    &= -(q^m - 1)\!\left(\frac{[\zeta]}{1 - [\zeta]} - \frac{[\zeta]^d}{1 - [\zeta]^d}\right)\\
    &= -\bigl(\can - \Frob_d^{\cyc}\{1\}\bigr)\!\left((q^m - 1)\frac{[\zeta]}{1 - [\zeta]}\right).
  \end{aligned}
  \end{equation}
  In particular, $\Li_1^{(d)}([\zeta])_q \neq \Li_1^{(d)}([\zeta]^{-1})_q$ in $\calC_R^{(d)}\{1\}$ whenever $[\zeta]^d \neq [\zeta]$ (for instance, for $\zeta = \zeta_5$, $d=2$, $m=6$), and their difference is an explicit Nygaard coboundary originating from the boundary shift $(1 - q^m[\zeta])/(1 - [\zeta])$ between the canonical Habiro lifts of $1-\zeta$ and $1-\zeta^{-1}$.
  \item Let $\tau : \calH_{R,m}^{(d)} \to \calH_{R,m}^{(d)}$ be the $R$-algebra involution induced by $q \mapsto q^{-1}$. Then $\tau$ preserves the ideal $([m]_q)$ and satisfies the exact module-level duality
  \begin{equation}\label{eq:w1-tau}
    \tau\!\left(\Li_1^{(d)}([\zeta])_q\right) = \Li_1^{(d)}([\zeta]^{-1})_q \qquad \text{in } \calC_R^{(d)}\{1\}.
  \end{equation}
\end{enumerate}
\end{proposition}

\subsection{Main Theorems in Weight Two}

Our first main theorem constructs the weight-$w$ cyclosyntomic complexes, equips them with an explicit associative cup product compatible with $p$-adic $q$-syntomic realization, and determines the exact integral structure of $H^*_{\qsyn}(R,\Z_p(2))$.

\begin{theorem}[Theorem A: Higher-Weight Cyclosyntomic Cohomology and Integral $q$-Syntomic Structure]\label{thm:A}
Let $R = \calO_K[1/\Delta]$ with $6 \mid \Delta$ and $\Delta_K \mid \Delta$, and let $d \ge 2$ satisfy $(d,\Delta)=1$.
\begin{enumerate}
  \item For every integer $w \ge 1$ and every $m \ge 1$ with $(m,\Delta)=1$, define the $m$-truncated weight-$w$ Nygaard and $d$-twisted cyclotomic modules
  \[
    \calN^{\ge w}\calC_{R,m}\{w\} := \frac{(q^m-1)^w \calH_{R,m}}{(q^m-1)^{w+1}\calH_{R,m}},
    \qquad
    \calC_{R,m}^{(d)}\{w\} := \frac{[m]_q^w \calH_{R,m}^{(d)}}{[m]_q^{w+1}\calH_{R,m}^{(d)}},
  \]
  with transition maps $F_{m'/m}\{w\}$ and $F_{m'/m}^{(d)}\{w\}$ for $m \mid m'$ given by Habiro restriction composed with division by $(m'/m)^w$. These transition maps are well-defined and surjective, so $\mathrm{R}^1\!\lim_{(m,\Delta)=1} = 0$, and the weight-$w$ cyclosyntomic complex
  \begin{equation}\label{eq:cycsyn-w}
    R\Gamma_{\CycSyn}\bigl(R,\Z(w)^{(d)}\bigr)
    := \left[\calN^{\ge w}\calC_R\{w\} \xrightarrow{\;\can - \Frob_d^{\cyc}\{w\}\;} \calC_R^{(d)}\{w\}\right]
  \end{equation}
  is concentrated in cohomological degrees $[0,1]$, where $\Frob_d^{\cyc}\{w\}$ sends $(q^m-1)^w(c_e(q))_{e\mid m}$ to $(q^m-1)^w(c_{e/d}(q^d))_{d\mid e\mid m}$.
  \item Multiplication in $\calH_{R,m}$ and $\calH_{R,m}^{(d)}$ induces an associative cochain cup product
  \[
    \cup : R\Gamma_{\CycSyn}\bigl(R,\Z(w_1)^{(d)}\bigr) \otimes_{\Z} R\Gamma_{\CycSyn}\bigl(R,\Z(w_2)^{(d)}\bigr)
    \longrightarrow R\Gamma_{\CycSyn}\bigl(R,\Z(w_1+w_2)^{(d)}\bigr),
  \]
  given on cochains $(a_i,b_i) \in \calN^{\ge w_i}\calC_R\{w_i\} \oplus \calC_R^{(d)}\{w_i\}$ by
  \begin{equation}\label{eq:cup-formula}
    (a_1,b_1) \cup (a_2,b_2) := \bigl(a_1 a_2,\; b_1\,\can(a_2) + \Frob_d^{\cyc}\{w_1\}(a_1)\,b_2\bigr),
  \end{equation}
  satisfying the graded Leibniz rule. Because $R\Gamma_{\CycSyn}(R,\Z(2)^{(d)})$ vanishes identically in degree~$2$, every cyclosyntomic symbol $\{u,v\}_{\CycSyn}^{(d)} := c_1^{\CycSyn}(u) \cup c_1^{\CycSyn}(v)$ ($u,v \in R^\times$) vanishes canonically at the cochain level in degree~$2$.
  \item For every prime $p \nmid \Delta$, $p$-adic completion along $m = p^r$ ($r \ge 1$) yields a multiplicative morphism of complexes
  \begin{equation}\label{eq:real-p}
  \begin{aligned}
    \realp : R\Gamma_{\CycSyn}\bigl(R,\Z(w)^{(p)}\bigr) &\longrightarrow R\Gamma_{\qsyn}\bigl(R,\Z_p(w)\bigr)\\
    &\simeq \left[(q-1)^w R^\wedge_p[\![q-1]\!] \xrightarrow{\;\can - \Frob_p^{\Prism}\{w\}\;} R^\wedge_p[\![q-1]\!]\right],
  \end{aligned}
  \end{equation}
  where $\Frob_p^{\Prism}\{w\}((q-1)^w f(q)) = (q-1)^w (\varphi_p f)(q^p)$. In weight $w = 2$, the differential $\delta_2 := \can - \Frob_p^{\Prism}\{2\}$ maps $(q-1)^3 R^\wedge_p[\![q-1]\!]$ isomorphically onto $(q-1)^3 R^\wedge_p[\![q-1]\!]$, inducing canonical $\Z_p$-module isomorphisms
  \begin{align}
    H^0_{\qsyn}(R,\Z_p(2)) &\cong (R^\wedge_p)^{\varphi_p = 1} \cdot (q-1)^2,\label{eq:H0-qsyn}\\
    H^1_{\qsyn}(R,\Z_p(2)) &\cong R^\wedge_p \;\oplus\; R^\wedge_p\cdot(q-1) \;\oplus\; \frac{R^\wedge_p}{(1-\varphi_p)R^\wedge_p}\cdot(q-1)^2.\label{eq:H1-qsyn}
  \end{align}
\end{enumerate}
\end{theorem}

In contrast to weight one, naively defining a weight-two $q$-polylogarithm as $\sum_{d \nmid k} T^k/[k]_q^2$ breaks both inversion antisymmetry and $\tau$-symmetry by a $(q-1)\Li_1^{(d)}(T)_q$ defect. Our second main theorem shows that shifting the numerator by $q^k$ simultaneously cures all three symmetries---already in the module $\calC_R^{(d)}\{2\}$ before taking cohomology---while producing the exact $q$-power Adams twist of \cite[Proposition~1.5(d)]{GSWZ25}.

\begin{theorem}[Theorem B: Shifted Habiro Dilogarithm and $q$-Kubert--Adams Law]\label{thm:B}
Let $\zeta \in \mu(R) \setminus \{1\}$ be a root of unity whose order divides $\Delta$, and let $d \ge 2$ satisfy $(d,\Delta)=1$. For every $m \ge 1$ with $(m,\Delta)=1$, set $[\zeta] = (\zeta^{1/e})_{e\mid m} \in \calH_{R,m}^{(d)}$ and define
\begin{equation}\label{eq:shifted-Li2-def}
  \calL_{2,m}^{(d)}([\zeta])_q := \left(\frac{1}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^k [\zeta]^k}{[k]_q^2}\right) [m]_q^2 \;\in\; \calC_{R,m}^{(d)}\{2\}.
\end{equation}
\begin{enumerate}
  \item \textbf{Poset Compatibility:} For all $m \mid m'$ coprime to $\Delta$, $F_{m'/m}^{(d)}\{2\}\bigl(\calL_{2,m'}^{(d)}([\zeta])_q\bigr) = \calL_{2,m}^{(d)}([\zeta])_q$. Thus $\wLi_2^{(d)}([\zeta])_q := \bigl(\calL_{2,m}^{(d)}([\zeta])_q\bigr)_{(m,\Delta)=1}$ defines a canonical global element of $\calC_R^{(d)}\{2\}$ and a cohomology class in $H^1_{\CycSyn}(R,\Z(2)^{(d)})$. Formally, $\wLi_2^{(d)}(T)_q = \sum_{d \nmid k \ge 1} q^k T^k/[k]_q^2$ satisfies the $q$-differential equation $T\nabla_q\bigl(\wLi_2^{(d)}(T)_q - (q-1)\Li_1^{(d)}(T)_q\bigr) = \Li_1^{(d)}(T)_q$, where $\nabla_q f(T) = (f(qT)-f(T))/((q-1)T)$.
  \item \textbf{Exact Inversion Antisymmetry:} Already in the module $\calC_R^{(d)}\{2\}$ (with zero coboundary correction),
  \begin{equation}\label{eq:w2-inversion}
    \wLi_2^{(d)}([\zeta])_q + \wLi_2^{(d)}([\zeta]^{-1})_q = 0.
  \end{equation}
  \item \textbf{Exact $\tau$-Invariance:} Under the ring involution $\tau(q) = q^{-1}$ acting on the module quotient $\calC_{R,m}^{(d)}\{2\}$,
  \begin{equation}\label{eq:w2-tau}
    \tau\!\left(\wLi_2^{(d)}([\zeta])_q\right) = \wLi_2^{(d)}([\zeta])_q \qquad \text{in } \calC_R^{(d)}\{2\}.
  \end{equation}
  \item \textbf{Exact $q$-Kubert--Adams Distribution Law:} For every integer $r \ge 1$ with $(r,d\Delta)=1$, assume $R$ contains the $r$-th roots of $\zeta$ (or pass to the \'etale extension $R[\mu_r,\zeta^{1/r}]$). Then in $\calC_R^{(d)}\{2\}|_r := \lim_{(m,r\Delta)=1} \calC_{R,m}^{(d)}\{2\}$,
  \begin{equation}\label{eq:kubert-adams}
    \sum_{\eta^r = \zeta} \wLi_2^{(d)}([\eta])_q = \frac{1}{r}\,\gamma_r^*\!\left(\wLi_2^{(d)}([\zeta])_q\right),
  \end{equation}
  where $\gamma_r^*$ acts on $q$-series via $q \mapsto q^r$ (and consequently sends the Breuil--Kisin generator $[m]_q^2$ to $[m]_{q^r}^2 \equiv (r^2/[r]_q^2)[m]_q^2 \pmod{[m]_q^3}$).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:B}(4) uncovers a fundamental phenomenon at finite cyclotomic levels: for a classical cyclotomic Bloch relation such as $2[\zeta_6] - 3[\zeta_3] = 0$ in $B(\Q(\sqrt{-3}))$, combining \eqref{eq:w2-inversion} and \eqref{eq:kubert-adams} at $r=2$ yields
\begin{equation}\label{eq:adams-twist-z6}
  2\wLi_2^{(d)}([\zeta_6])_q - 3\wLi_2^{(d)}([\zeta_3])_q
  = \bigl(\gamma_2^* - \mathrm{id}\bigr)\!\left(\wLi_2^{(d)}([\zeta_3])_q\right) \;\in\; \calC_R^{(d)}\{2\},
\end{equation}
which is \emph{strictly nonzero} at finite cyclotomic levels (e.g.\ $m=d=5$) because $\gamma_2^*$ moves the root of unity $q = \zeta_m \mapsto \zeta_m^2$. Our third main theorem proves that under the $p$-adic realization $\realp$ at any prime $p \nmid \Delta$, this global $q$-Adams twist collapses \emph{integrally} into a prismatic Nygaard coboundary, identifying $\realp(\wLi_2^{(p)}([\zeta])_q)$ with Coleman's $p$-adic dilogarithm $D_p(\zeta)$ and yielding an unconditional local $q$-syntomic regulator on the full Bloch group $B(K)$.

\begin{theorem}[Theorem C: Bernoulli--Eulerian Prismatic Coboundary, Integral Coleman Comparison, and Bloch Regulator]\label{thm:C}
Let $R = \calO_K[1/\Delta]$ with $6 \mid \Delta$ and $\Delta_K \mid \Delta$, and let $p \nmid \Delta$ be any prime (hence $p \ge 5$ is unramified in $K$).
\begin{enumerate}
  \item \textbf{Closed Rational Coboundary Series:} Define the regularized $q$-dilogarithm kernel
  \begin{equation}\label{eq:kernel-expansion}
    \frac{q^k}{(q^k-1)^2} - \frac{1}{k^2(\log q)^2}
    = -\sum_{s=0}^\infty \frac{(2s+1)B_{2s+2}}{(2s+2)!}\,k^{2s}(\log q)^{2s}
    = \sum_{n=0}^\infty c_n(k)(q-1)^n,
  \end{equation}
  where $B_{2s+2}$ are Bernoulli numbers and each $c_n(k) \in \Q[k^2]$ is a polynomial in $k^2$ of degree $\le n$ in $k$ ($c_0 = -1/12$, $c_1 = 0$, $c_2 = k^2/240$, $c_3 = -k^2/240$, $\dots$). Then
  \[
    \Psi(T,q) := \sum_{n=0}^\infty \Psi_n(T)(q-1)^n, \qquad \Psi_n(T) := \sum_{k=1}^\infty c_n(k)T^k \in \Q\!\left[T,\frac{1}{1-T}\right],
  \]
  belongs to $\Q[T,(1-T)^{-1}][\![q-1]\!]$ (with $\Psi_n(\zeta) \in R^\wedge_p$ for $0 \le n \le p-4$) and satisfies in $K_p[\![q-1]\!]$ the exact prismatic coboundary identity
  \begin{equation}\label{eq:rational-coboundary}
    \wLi_2^{(p)}(\zeta)_q - \left(\frac{q-1}{\log q}\right)^{\!2} \Li_2^{(p)}(\zeta)
    = \bigl(\can - \Frob_p^{\Prism}\{2\}\bigr)\Bigl((q-1)^2 \Psi(\zeta,q)\Bigr)
  \end{equation}
  for every $\zeta \in \mu(R^\wedge_p)\setminus\{1\}$, where $\Li_2^{(p)}(\zeta) = (1 - p^{-2}\varphi_p)D_p(\zeta) \in R^\wedge_p$.
  \item \textbf{Integral $q$-Syntomic Realization:} Although $\Psi(\zeta,q)$ acquires Kummer--Bernoulli denominators divisible by $p$ starting at degree $(q-1)^{p-3}$, the quadratic truncation $1 + (q-1) + \frac{1}{12}(q-1)^2$ of $((q-1)/\log q)^2$ and $\Psi_0(\zeta) = -\zeta/(12(1-\zeta))$ belong to $R^\wedge_p$ for every $p \ge 5$, while $(q-1)^3 R^\wedge_p[\![q-1]\!] \subset \mathrm{im}(\can - \Frob_p^{\Prism}\{2\})$ integrally by Theorem~\ref{thm:A}(3). Consequently, integrally in $H^1_{\qsyn}(R,\Z_p(2))$,
  \begin{equation}\label{eq:integral-comparison}
    \realp\!\left(\wLi_2^{(p)}([\zeta])_q\right)
    = \left[\left(1 + (q-1) + \frac{1}{12}(q-1)^2\right)(1 - p^{-2}\varphi_p)D_p(\zeta)\right].
  \end{equation}
  \item \textbf{Unconditional $q$-Syntomic Regulator on the Bloch Group and Compatibility with \cite{GSWZ25}:} Define the $q$-Todd embedding $\iota_{p,q} : R^\wedge_p \hookrightarrow H^1_{\qsyn}(R,\Z_p(2))$ by $\alpha \mapsto [(1 + (q-1) + \frac{1}{12}(q-1)^2)\alpha]$. Composing with $(1 - p^{-2}\varphi_p)D_p : K_3(K_p;\Z_p) \xrightarrow{\cong} R^\wedge_p$ (\cite[Theorem~3.4]{GSWZ25}) yields an injective $\Z_p$-linear local regulator
  \begin{equation}\label{eq:bloch-reg}
    \reg_{\qsyn,2}^{(p)} : B(K) \longrightarrow K_3(K_p;\Z_p) \xhookrightarrow{\;\iota_{p,q}\circ(1-p^{-2}\varphi_p)D_p\;} H^1_{\qsyn}(R,\Z_p(2))
  \end{equation}
  that vanishes on all five-term dilogarithm relations $\calR_5(x,y)$ and is uniquely characterized on local roots of unity $\zeta \in \mu(K_p)\setminus\{1\}$ by $\reg_{\qsyn,2}^{(p)}([\zeta]) = \realp(\wLi_2^{(p)}([\zeta])_q)$. Moreover, $\reg_{\qsyn,2}^{(p)}([\zeta])$ equals $(q-1)^2$ times the logarithmic Frobenius-gluing anomaly of the Pochhammer section $\Psi_{[\zeta],p,1}$ of $\calH_{R^\wedge_p,[\zeta]}$ in \cite[Theorem~3.9]{GSWZ25}.
\end{enumerate}
\end{theorem}

\subsection{Organization of the Paper}

Section~\ref{sec:w1} reviews truncated Habiro rings and big $q$-Witt vectors following \cite{Wag25a,Wag25b,BG26} and proves Proposition~\ref{prop:intro-w1}. Section~\ref{sec:thmA} develops the weight-$w$ cyclosyntomic complexes, the associative cochain cup product, and the Banach contraction proof of Theorem~\ref{thm:A}. Section~\ref{sec:thmB} establishes Theorem~\ref{thm:B} by direct modular $q$-integer algebra avoiding zero-divisor division. Section~\ref{sec:thmC} proves Theorem~\ref{thm:C}, tabulates the closed rational functions $\Psi_n(T)$ for $0 \le n \le 6$, and establishes the bridge to the Pochhammer cocycles of \cite{GSWZ25}. Section~\ref{sec:examples} presents explicit $p$-adic arithmetic evaluations on $\Q(\sqrt{-3})$, $\Q(\sqrt{5})$, and $\Q(\sqrt{-7})$ together with a summary of our symbolic and pure-kernel Lean~4 verification suite.

\section{Truncated Habiro Rings and the Weight-One Coboundary Refinement}\label{sec:w1}

Let $R = \calO_K[1/\Delta]$ with $6 \mid \Delta$ and $\Delta_K \mid \Delta$, so that $R$ is finite \'etale over $\Z[1/\Delta]$. For each integer $n \ge 1$, write $[n]_q := (q^n-1)/(q-1) = \prod_{1 < e \mid n} \Phi_e(q) \in \Z[q]$, where $\Phi_e(q)$ is the $e$-th cyclotomic polynomial.

\subsection{Truncated Habiro Rings and \texorpdfstring{$q$}{q}-Ghost Injectivity}

Recall from \cite[Definition~1.1]{GSWZ25} and \cite[Variants~3.2--3.3]{BG26} that for any integer $m \ge 1$, the \emph{$m$-truncated Habiro ring} of $R$ is the subring
\begin{equation}\label{eq:habiro-m}
\begin{aligned}
  \calH_{R,m} := \Bigl\{(f_e(q))_{e \mid m} \in \prod_{e \mid m} R[q]^\wedge_{\Phi_e(q)} \;\Big|\;
  &\text{for all primes } p \text{ with } pe \mid m,\\[-3pt]
  &f_e(q) = \varphi_p(f_{pe}(q)) \text{ in } R^\wedge_p[q]^\wedge_{(\Phi_e(q),\Phi_{pe}(q))}\Bigr\},
\end{aligned}
\end{equation}
where $\varphi_p : R^\wedge_p[q] \to R^\wedge_p[q]$ acts as the unique Frobenius lift on the unramified $p$-adic completion $R^\wedge_p$ (when $p \nmid \Delta$) and sends $q \mapsto q^p$ (when $(m,\Delta)=1$, every prime $p \mid m$ satisfies $p \nmid \Delta$). For an integer $d \ge 2$ with $(d,\Delta)=1$, the \emph{$m$-truncated Habiro ring at $d$} is the localization
\begin{equation}\label{eq:habiro-md}
\begin{aligned}
  \calH_{R,m}^{(d)} := \Bigl\{(c_e(q))_{d \mid e \mid m} \in \prod_{d \mid e \mid m} R[q]^\wedge_{\Phi_e(q)} \;\Big|\;
  &c_e(q) = \varphi_p(c_{pe}(q)) \text{ for } d \mid e,\; pe \mid m\Bigr\}\\[-3pt]
  &\qquad\qquad\qquad \times \left[\frac{1}{\Phi_{e'}(q)} \;\middle|\; e' \mid m,\; d \nmid e' > 1\right].
\end{aligned}
\end{equation}
Note that $\calH_{R,m}^{(d)} = 0$ unless $d \mid m$. When $d \mid m$, every cyclotomic factor $\Phi_{e'}(q)$ of $[m]_q$ with $d \nmid e' > 1$ is already inverted in $\calH_{R,m}^{(d)}$, so the principal ideals $([m]_q)$ and $(\Phi^{(d)}_m(q))$ in $\calH_{R,m}^{(d)}$---where $\Phi^{(d)}_m(q) := \prod_{d \mid e \mid m} \Phi_e(q)$---coincide:
\begin{equation}\label{eq:ideal-equality}
  [m]_q \calH_{R,m}^{(d)} = \Phi^{(d)}_m(q)\calH_{R,m}^{(d)}.
\end{equation}
In contrast, $q-1 = \Phi_1(q)$ is \emph{not} inverted in $\calH_{R,m}^{(d)}$ (since $d \ge 2$ excludes $e'=1$ from $d \nmid e' > 1$), which is why $(q^m-1) = (q-1)[m]_q$ differs from $[m]_q$ by the Tate-twist factor $(q-1)$.

\begin{lemma}[Flatness and $q$-Ghost Injectivity; cf.\ {\cite[Theorem~2.9]{Wag25b}, \cite[Lemma~3.6]{BG26}}]\label{lem:qghost}
Let $(m,\Delta)=1$ and let $(n_e)_{e \mid m}$ be non-negative integers.
\begin{enumerate}
  \item The quotient $\calH_{R,m}/\prod_{e\mid m}\Phi_e(q)^{n_e}$ is flat over $\Z[q]/\prod_{e\mid m}\Phi_e(q)^{n_e}$ (hence torsion-free as an abelian group), and the $q$-ghost projection
  \[
    \gh : \calH_{R,m}\Big/\prod_{e \mid m}\Phi_e(q)^{n_e} \;\hookrightarrow\; \prod_{e \mid m} R[q]/\Phi_e(q)^{n_e}
  \]
  is injective. For $n_e = 1$, $\calH_{R,m}/(q^m-1) \cong \qW_m(R)$ recovers Wagner's $m$-truncated big $q$-Witt ring.
  \item For $d \ge 2$ with $(d,\Delta)=1$ and any $w \ge 0$, $\calH_{R,m}^{(d)}/[m]_q^{w+1}\calH_{R,m}^{(d)}$ is flat over $\Z$ and embeds via $\gh^{(d)}$ into $\prod_{d \mid e \mid m} (R[q]/\Phi_e(q)^{w+1})[\Phi_{e'}(q)^{-1} : d \nmid e' > 1, e' \mid m]$.
  \item For every integer $k \ge 1$ with $d \nmid k$, the $q$-integer $[k]_q = \prod_{1 < e' \mid k} \Phi_{e'}(q)$ is a \emph{unit} in $\calH_{R,m}^{(d)}/[m]_q^{w+1}\calH_{R,m}^{(d)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (1) and (2) follow from Wagner's \'etale base-change theorem \cite[Theorem~2.9]{Wag25b} applied to $\Z \to R$ outside $\Delta$, together with \cite[Lemma~3.6]{BG26} after localizing at $\{\Phi_{e'}(q) : d \nmid e' > 1, e' \mid m\}$. For (3), observe that if $e' > 1$ divides $k$ and $d \nmid k$, then necessarily $d \nmid e'$. Over any component $R[q]/\Phi_e(q)^{w+1}$ with $d \mid e \mid m$, the resultant of $\Phi_e(q)$ and $\Phi_{e'}(q)$ in $\Z[q]$ equals $1$ unless $e/e' = p^s$ ($s \in \Z\setminus\{0\}$) for some prime $p$ \cite{Apostol70}. We cannot have $e' = p^s e$ with $s \ge 1$, as $d \mid e \mid e' \mid k$ would contradict $d \nmid k$; if instead $e = p^s e'$ with $s \ge 1$, then $e' \mid e \mid m$ with $d \nmid e' > 1$, so $\Phi_{e'}(q)$ already belongs to the inverted multiplicative set in \eqref{eq:habiro-md}. Thus every factor $\Phi_{e'}(q)$ of $[k]_q$ is either explicitly inverted in $\calH_{R,m}^{(d)}$ or coprime to $\Phi_e(q)$ in $\Z[q]$ with resultant~$1$, proving that $[k]_q$ is a unit in $\calH_{R,m}^{(d)}/[m]_q^{w+1}\calH_{R,m}^{(d)}$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:intro-w1}}

Let $\zeta \in \mu(R)\setminus\{1\}$ have order $g \ge 2$. If $g=2$ ($\zeta=-1$), $1-\zeta = 2 \in R^\times$ because $6 \mid \Delta$; if $g > 2$, every prime dividing $g$ ramifies in $\Q(\zeta) \subseteq K$, so $g$ divides a power of $\Delta_K \mid \Delta$, whence $g \in R^\times$ and $1 - \zeta \in R^\times$. For $(m,\Delta)=1$, $m$ is invertible modulo $g$, so $\zeta$ admits a unique $m$-th root $\zeta^{1/m} \in \langle\zeta\rangle \subset R^\times$, and $[\zeta] := (\zeta^{1/e})_{e\mid m} \in \calH_{R,m}$ satisfies $1 - [\zeta]^r \in \calH_{R,m}^\times$ for every integer $r$ coprime to $\Delta$ (in particular for $r \in \{1, d, m\}$).

\begin{proof}[Proof of Proposition~\ref{prop:intro-w1}]
Fix $(m,\Delta)=1$ with $d \mid m$ (if $d \nmid m$, $\calC_{R,m}^{(d)}\{1\} = 0$). By \cite[Definition~4.18]{BG26},
\[
  \Li_1^{(d)}([\zeta])_q = \frac{[m]_q}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{[\zeta]^k}{[k]_q} \;\in\; \frac{[m]_q \calH_{R,m}^{(d)}}{[m]_q^2 \calH_{R,m}^{(d)}}.
\]
To evaluate $\Li_1^{(d)}([\zeta]^{-1})_q$, substitute $j = m - k$. Because $d \mid m$, the condition $d \nmid j$ for $0 < j < m$ is equivalent to $d \nmid k$ for $0 < k < m$. Using $1/(1 - [\zeta]^{-m}) = -[\zeta]^m/(1 - [\zeta]^m)$ and $[\zeta]^m \cdot [\zeta]^{-(m-k)} = [\zeta]^k$, we obtain
\begin{equation}\label{eq:li1-inv-step1}
  \Li_1^{(d)}([\zeta]^{-1})_q
  = -\frac{[m]_q}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{[\zeta]^k}{[m-k]_q} \;\in\; \frac{[m]_q \calH_{R,m}^{(d)}}{[m]_q^2 \calH_{R,m}^{(d)}}.
\end{equation}
In $\Z[q]$, dividing $q^m - 1 = (q^k - 1) + q^k(q^{m-k} - 1)$ by $q - 1$ yields
\begin{equation}\label{eq:mq-reflection}
  [m]_q = [k]_q + q^k [m-k]_q \quad\Longrightarrow\quad q^k [m-k]_q = [m]_q - [k]_q.
\end{equation}
By Lemma~\ref{lem:qghost}(3), both $[k]_q$ and $[m-k]_q$ are units in $\calH_{R,m}^{(d)}/[m]_q^2\calH_{R,m}^{(d)}$. Cross-multiplying in $\calH_{R,m}^{(d)}$ gives
\[
  \frac{1}{[m-k]_q} + \frac{q^k}{[k]_q} = \frac{[k]_q + q^k[m-k]_q}{[k]_q[m-k]_q} = \frac{[m]_q}{[k]_q[m-k]_q} \;\in\; [m]_q \calH_{R,m}^{(d)}.
\]
Multiplying by $[m]_q$ annihilates the right-hand side modulo $[m]_q^2 \calH_{R,m}^{(d)}$, yielding
\begin{equation}\label{eq:li1-inv-qk}
  \Li_1^{(d)}([\zeta]^{-1})_q = \frac{[m]_q}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^k [\zeta]^k}{[k]_q} \qquad \text{in } \calC_{R,m}^{(d)}\{1\}.
\end{equation}
Subtracting \eqref{eq:li1-inv-qk} from $\Li_1^{(d)}([\zeta])_q$ and noting that $(1 - q^k)/[k]_q = -(q - 1)$ in $\Z[q]$ cancels every $[k]_q$ denominator identically:
\begin{align*}
  \Li_1^{(d)}([\zeta])_q - \Li_1^{(d)}([\zeta]^{-1})_q
  &= -\frac{(q-1)[m]_q}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} [\zeta]^k
   = -\frac{q^m - 1}{1 - [\zeta]^m}\left(\sum_{k=1}^{m-1} [\zeta]^k - \sum_{\ell=1}^{m/d - 1} [\zeta]^{d\ell}\right)\\
  &= -\frac{q^m - 1}{1 - [\zeta]^m}\left(\frac{[\zeta](1 - [\zeta]^m)}{1 - [\zeta]} - [\zeta]^m - \frac{[\zeta]^d(1 - [\zeta]^m)}{1 - [\zeta]^d} + [\zeta]^m\right)\\
  &= -(q^m - 1)\left(\frac{[\zeta]}{1 - [\zeta]} - \frac{[\zeta]^d}{1 - [\zeta]^d}\right).
\end{align*}
Consider $\eta_m := (q^m - 1)\frac{[\zeta]}{1 - [\zeta]} \in \calN^{\ge 1}\calC_{R,m}\{1\}$. On each $e$-th ghost component ($d \mid e \mid m$), $\Frob_d^{\cyc}\{1\}$ replaces $c_e(q)$ by $c_{e/d}(q^d)$; since $[\zeta]_{e/d} = \zeta^{d/e} = (\zeta^{1/e})^d = [\zeta]_e^d$, we have $\Frob_d^{\cyc}\{1\}(\eta_m) = (q^m - 1)\frac{[\zeta]^d}{1 - [\zeta]^d}$, proving \eqref{eq:w1-coboundary}. On the $e=d$ ghost component $R[q]/\Phi_d(q)^2$, $\Phi_d(q)$ divides $q^m - 1$ to multiplicity one, so $q^m - 1 \not\equiv 0 \pmod{\Phi_d(q)^2}$, while $\zeta^{1/d}/(1-\zeta^{1/d}) - \zeta/(1-\zeta) \neq 0$ whenever $\zeta^{d-1} \neq 1$. Hence \eqref{eq:w1-coboundary} is nonzero in $\calC_{R,m}^{(d)}\{1\}$.

For part (2), the $R$-linear substitution $\tau(q) = q^{-1}$ commutes with $\varphi_p$ (as $(q^{-1})^p = (q^p)^{-1}$), fixes $[\zeta]$ componentwise, and sends $\Phi_e(q)$ to $q^{-\varphi(e)}\Phi_e(q)$ for $e > 1$, inducing a ring involution on $\calH_{R,m}^{(d)}$ preserving $([m]_q)$. For $0 < k < m$,
\[
  \tau\!\left(\frac{[m]_q}{[k]_q}\right)
  = \frac{q^{-m}-1}{q^{-k}-1}
  = q^k \cdot q^{-m} \frac{[m]_q}{[k]_q}.
\]
Because $q^{-m} - 1 = -q^{-m}(q-1)[m]_q \in [m]_q\calH_{R,m}^{(d)}$, multiplying by $[m]_q$ yields $q^{-m}[m]_q \equiv [m]_q \pmod{[m]_q^2}$. Thus $\tau([m]_q/[k]_q) \equiv q^k [m]_q/[k]_q \pmod{[m]_q^2}$, matching \eqref{eq:li1-inv-qk} and proving \eqref{eq:w1-tau}.
\end{proof}

\section{Higher-Weight Cyclosyntomic Cohomology and \texorpdfstring{$q$}{q}-Syntomic Structure}\label{sec:thmA}

We now construct the weight-$w$ cyclosyntomic complexes for all $w \ge 1$ and prove Theorem~\ref{thm:A}.

\subsection{Filtered Modules and Vanishing of Derived Limits}

\begin{lemma}[Division and Surjectivity along the Divisibility Poset]\label{lem:transition-w}
Let $w \ge 1$ and let $m \mid m'$ be positive integers with $(m',\Delta)=1$.
\begin{enumerate}
  \item In $\Z[q]$, write $r = m'/m$. Then
  \begin{equation}\label{eq:qm-ratio}
    q^{m'} - 1 = [r]_{q^m}(q^m - 1), \qquad [m']_q = [r]_{q^m}[m]_q,
  \end{equation}
  and $[r]_{q^m} - r = \sum_{j=1}^{r-1} (q^{jm} - 1) \in (q^m - 1)\Z[q] \subseteq ([m]_q)\Z[q]$. Consequently,
  \[
    [r]_{q^m}^w \equiv r^w \pmod{(q^m-1)\Z[q]} \quad\text{and}\quad [r]_{q^m}^w \equiv r^w \pmod{[m]_q\Z[q]}.
  \]
  \item Let $\mathrm{res}_{m'/m} : \calH_{R,m'} \to \calH_{R,m}$ be the forgetful projection $(f_e)_{e\mid m'} \mapsto (f_e)_{e\mid m}$. For every $f \in \calH_{R,m'}$, $\mathrm{res}_{m'/m}((q^{m'}-1)^w f) \equiv r^w (q^m-1)^w \mathrm{res}_{m'/m}(f) \pmod{(q^m-1)^{w+1}\calH_{R,m}}$. Since $\calN^{\ge w}\calC_{R,m}\{w\}$ is $r$-torsion-free by Lemma~\ref{lem:qghost}(1), division by $r^w$ defines a unique $\Z[q]$-module transition map
  \[
    F_{m'/m}\{w\} : \calN^{\ge w}\calC_{R,m'}\{w\} \longrightarrow \calN^{\ge w}\calC_{R,m}\{w\},
    \qquad (q^{m'}-1)^w f \longmapsto (q^m-1)^w \mathrm{res}_{m'/m}(f).
  \]
  \item Similarly, for $d \ge 2$ with $(d,\Delta)=1$, restriction $\mathrm{res}^{(d)}_{m'/m} : \calH_{R,m'}^{(d)} \to \calH_{R,m}^{(d)}$ and division by $r^w$ define a unique $\Z[q]$-module transition map
  \[
    F_{m'/m}^{(d)}\{w\} : \calC_{R,m'}^{(d)}\{w\} \longrightarrow \calC_{R,m}^{(d)}\{w\},
    \qquad [m']_q^w c \longmapsto [m]_q^w \mathrm{res}^{(d)}_{m'/m}(c),
  \]
  satisfying $F_{m'/m}^{(d)}\{w\} \circ F_{m''/m'}^{(d)}\{w\} = F_{m''/m}^{(d)}\{w\}$ for $m \mid m' \mid m''$.
  \item Both $F_{m'/m}\{w\}$ and $F_{m'/m}^{(d)}\{w\}$ are surjective for all $m \mid m'$ with $(m',\Delta)=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (1)--(3) follow from $(q^m-1)^w([r]_{q^m}^w - r^w) \in (q^m-1)^{w+1}\Z[q]$ and $[m]_q^w([r]_{q^m}^w - r^w) \in [m]_q^{w+1}\Z[q]$ together with $\Z$-flatness (Lemma~\ref{lem:qghost}): if $g = (q^{m'}-1)^w f$, then $\mathrm{res}_{m'/m}(g) \equiv r^w (q^m-1)^w \mathrm{res}_{m'/m}(f) \pmod{(q^m-1)^{w+1}}$, and because $\calN^{\ge w}\calC_{R,m}\{w\}$ is $r$-torsion-free, the unique element dividing $\mathrm{res}_{m'/m}(g)$ by $r^w$ is independent of the representative $f$.

For part (4), by induction on the prime factors of $m'/m$ it suffices to prove surjectivity for $m' = pm$ where $p \nmid \Delta$ is prime. By \cite[Theorem~2.9]{Wag25b} and \cite[Remark~3.4]{BG26}, $\calH_{R,pm} \to \calH_{R,m}$ is surjective because for each divisor $e' = p^{v_p(m)+1}e_0$ ($e_0 \mid m$, $p \nmid e_0$), the Frobenius $\varphi_p : R^\wedge_p \xrightarrow{\cong} R^\wedge_p$ on the unramified completion $R^\wedge_p$ is an isomorphism, allowing one to lift $f_{e'/p}(q)$ across $\varphi_p$ and patch over $R[q]^\wedge_{\Phi_{e'}(q)}$ via Beauville--Laszlo gluing. Surjectivity of $\calH_{R,pm} \twoheadrightarrow \calH_{R,m}$ gives surjectivity of $F_{pm/m}\{w\}$, and localizing at $\{\Phi_{e'}(q) : d \nmid e' > 1, e' \mid m\}$ yields surjectivity of $F_{pm/m}^{(d)}\{w\}$.
\end{proof}

Define the inverse limits over the directed poset of integers $m \ge 1$ coprime to $\Delta$:
\[
  \calN^{\ge w}\calC_R\{w\} := \lim_{(m,\Delta)=1} \calN^{\ge w}\calC_{R,m}\{w\},
  \qquad
  \calC_R^{(d)}\{w\} := \lim_{(m,\Delta)=1} \calC_{R,m}^{(d)}\{w\}.
\]
Since $\{m \ge 1 : (m,\Delta)=1\}$ admits a cofinal countable chain $m_1 \mid m_2 \mid m_3 \mid \cdots$ with surjective transition maps by Lemma~\ref{lem:transition-w}(4), the Mittag-Leffler condition holds and $\mathrm{R}^1\!\lim_{(m,\Delta)=1} = 0$.

For each $m$ with $(m,\Delta)=1$, define $\can, \Frob_d^{\cyc}\{w\} : \calN^{\ge w}\calC_{R,m}\{w\} \to \calC_{R,m}^{(d)}\{w\}$ as follows:
\begin{itemize}
  \item $\can$ is induced by $(q^m-1)^w = (q-1)^w [m]_q^w$, mapping $(q^m-1)^w (c_e(q))_{e\mid m} \mapsto [m]_q^w ((q-1)^w c_e(q))_{d\mid e\mid m}$.
  \item $\Frob_d^{\cyc}\{w\}$ is the composite $F_{dm/m}^{(d)}\{w\} \circ \Frob_d^{\Hab}$:
  \[
    \frac{(q^m-1)^w\calH_{R,m}}{(q^m-1)^{w+1}\calH_{R,m}}
    \xrightarrow{\;\Frob_d^{\Hab}\;}
    \frac{(q^{dm}-1)^w\calH_{R,dm}^{(d)}}{(q^{dm}-1)^{w+1}\calH_{R,dm}^{(d)}}
    \xrightarrow{\;F_{dm/m}^{(d)}\{w\}\;}
    \frac{[m]_q^w \calH_{R,m}^{(d)}}{[m]_q^{w+1}\calH_{R,m}^{(d)}},
  \]
  which maps $(q^m-1)^w(c_e(q))_{e\mid m} \mapsto (q^m-1)^w (c_{e/d}(q^d))_{d\mid e\mid m}$ since $(q^{dm}-1)^w = (q-1)^w [dm]_q^w$ and $F_{dm/m}^{(d)}\{w\}$ sends $[dm]_q^w \mapsto [m]_q^w$.
\end{itemize}
Both maps commute with $F_{m'/m}\{w\}$ and $F_{m'/m}^{(d)}\{w\}$, defining the weight-$w$ cyclosyntomic complex \eqref{eq:cycsyn-w} concentrated in degrees $[0,1]$.

\subsection{Associative Cup Product and Integral Decomposition of \texorpdfstring{$H^*_{\qsyn}(R,\Z_p(2))$}{H*q-syn(R, Zp(2))}}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Part (1) is established above. For part (2), at each finite level $m$, multiplication in $\calH_{R,m}$ and $\calH_{R,m}^{(d)}$ induces natural bilinear pairings
\begin{align*}
  \calN^{\ge w_1}\calC_{R,m}\{w_1\} \times \calN^{\ge w_2}\calC_{R,m}\{w_2\}
  &\longrightarrow \calN^{\ge w_1+w_2}\calC_{R,m}\{w_1+w_2\},\\
  \bigl((q^m-1)^{w_1}f_1,\,(q^m-1)^{w_2}f_2\bigr)
  &\longmapsto (q^m-1)^{w_1+w_2}f_1 f_2,
\end{align*}
and similarly $([m]_q^{w_1}c_1, [m]_q^{w_2}c_2) \mapsto [m]_q^{w_1+w_2}c_1 c_2$ on $\calC_{R,m}^{(d)}\{\bullet\}$. Because $(m'/m)^{-w_1}(m'/m)^{-w_2} = (m'/m)^{-(w_1+w_2)}$, both pairings pass to the inverse limit over $(m,\Delta)=1$. Moreover, $\can$ and $\Frob_d^{\cyc}\{\bullet\}$ are multiplicative across weights: for $a_i = (q^m-1)^{w_i}(c_{i,e}(q))_{e\mid m}$, we have $\can(a_1 a_2) = \can(a_1)\can(a_2)$ and
\begin{align*}
  \Frob_d^{\cyc}\{w_1+w_2\}(a_1 a_2)
  &= (q^m-1)^{w_1+w_2}\bigl(c_{1,e/d}(q^d)c_{2,e/d}(q^d)\bigr)_{d\mid e\mid m}\\
  &= \Frob_d^{\cyc}\{w_1\}(a_1)\,\Frob_d^{\cyc}\{w_2\}(a_2).
\end{align*}
Write $\partial_w = \can - \Frob_d^{\cyc}\{w\}$ on $C^\bullet(w) = [C^0(w) \xrightarrow{\partial_w} C^1(w)]$. Defining the cup product by
\begin{align*}
  a_1 \cup a_2 &:= a_1 a_2 \in C^0(w_1+w_2), &
  a_1 \cup b_2 &:= \Frob_d^{\cyc}\{w_1\}(a_1)\,b_2 \in C^1(w_1+w_2),\\
  b_1 \cup a_2 &:= b_1\,\can(a_2) \in C^1(w_1+w_2), &
  b_1 \cup b_2 &:= 0,
\end{align*}
associativity follows from multiplicativity of $\can$ and $\Frob_d^{\cyc}$, while the graded Leibniz rule in total degree~$1$ holds by the telescopic identity
\begin{align*}
  \partial_{w_1+w_2}(a_1 \cup a_2)
  &= \can(a_1)\can(a_2) - \Frob_d^{\cyc}(a_1)\Frob_d^{\cyc}(a_2)\\
  &= \bigl(\can(a_1)-\Frob_d^{\cyc}(a_1)\bigr)\can(a_2) + \Frob_d^{\cyc}(a_1)\bigl(\can(a_2)-\Frob_d^{\cyc}(a_2)\bigr)\\
  &= (\partial_{w_1}a_1)\cup a_2 + a_1 \cup (\partial_{w_2}a_2).
\end{align*}
In total degree~$2$, all terms lie in $C^2(w_1+w_2)=0$. Since $c_1^{\CycSyn}(u)$ is represented by a degree-$1$ cocycle $(0,b_u)$, the cochain cup product $(0,b_u)\cup(0,b_v) = (0,0)$ vanishes identically.

For part (3), fix a prime $p \nmid \Delta$. Restricting the inverse limit to $m = p^r$ ($r \ge 1$) and projecting onto $p$-adic completions induces $\realp^{(r)} : \calC_{R,p^r}^{(p)}\{w\} \to R^\wedge_p[q]/[p^r]_q$, $[p^r]_q^w c \mapsto \bar{c}$, and maps $(q^{p^r}-1)^w f = (q-1)^w [p^r]_q^w f \in \calN^{\ge w}\calC_{R,p^r}\{w\}$ to $(q-1)^w \bar{f} \in (q-1)^w R^\wedge_p[q]/[p^r]_q$. Because $[p^r]_{1+x} \in (p,x)^r \Z_p[\![x]\!]$, passing to $r \to \infty$ gives $\lim_{r} R^\wedge_p[q]/[p^r]_q \cong R^\wedge_p[\![q-1]\!]$, intertwining $\can$ with the inclusion $(q-1)^w R^\wedge_p[\![q-1]\!] \hookrightarrow R^\wedge_p[\![q-1]\!]$ and intertwining $\Frob_p^{\cyc}\{w\}$ with the Breuil--Kisin divided Frobenius \cite[\S 7]{AMMN22}, \cite[3.20]{Wag25b}:
\[
  \Frob_p^{\Prism}\{w\}\bigl((q-1)^w f(q)\bigr)
  = \frac{\varphi_p\bigl((q-1)^w f(q)\bigr)}{[p]_q^w}
  = \frac{(q^p-1)^w (\varphi_p f)(q^p)}{[p]_q^w}
  = (q-1)^w (\varphi_p f)(q^p).
\]
Multiplicativity of $\realp$ is immediate because dividing by $[p^r]_q^{w_1}$ and $[p^r]_q^{w_2}$ composes to dividing by $[p^r]_q^{w_1+w_2}$.

Finally, put $A = R^\wedge_p$ and $x = q - 1$, and consider $\delta_2 = \can - \Frob_p^{\Prism}\{2\} : x^2 A[\![x]\!] \to A[\![x]\!]$. For any $f(x) = \sum_{n=0}^\infty a_n x^n \in A[\![x]\!]$, we have
\begin{equation}\label{eq:delta2-explicit}
  \delta_2\bigl(x^2 f(x)\bigr) = x^2 \sum_{n=0}^\infty \Bigl(a_n x^n - \varphi_p(a_n)\bigl((1+x)^p - 1\bigr)^n\Bigr) \;\in\; x^2 A[\![x]\!].
\end{equation}
Notice two structural properties of \eqref{eq:delta2-explicit}:
\begin{enumerate}
  \item[(i)] For $n = 0$, $((1+x)^p - 1)^0 = 1$, so $\delta_2(a_0 x^2) = (a_0 - \varphi_p(a_0))x^2$ is purely homogeneous of degree~$2$ in $x$ with zero higher-degree tail.
  \item[(ii)] For every $n \ge 1$, $((1+x)^p - 1)^n = p^n x^n + x^{n+1} P_n(x)$ with $P_n(x) \in \Z[x]$. On the $x$-adic graded piece $x^{n+2}A/x^{n+3}A$, $\delta_2$ therefore induces
  \[
    \mathrm{gr}^{n+2}(\delta_2) : A \longrightarrow A, \qquad a_n \longmapsto a_n - p^n \varphi_p(a_n).
  \]
  Because $A = R^\wedge_p$ is $p$-adically complete and $n \ge 1$, the geometric series $\sum_{j=0}^\infty p^{nj}\varphi_p^j$ converges in $\mathrm{End}_{\Z_p}(A)$ to a two-sided inverse $(1 - p^n\varphi_p)^{-1} : A \xrightarrow{\cong} A$.
\end{enumerate}
Since $x^3 A[\![x]\!]$ is complete and separated for the $x$-adic filtration and $\mathrm{gr}^{n+2}(\delta_2)$ is an isomorphism for every $n \ge 1$, the restriction of $\delta_2$ is an isomorphism of $\Z_p$-modules:
\begin{equation}\label{eq:banach-iso}
  \delta_2\big|_{x^3 A[\![x]\!]} : x^3 A[\![x]\!] \xrightarrow{\;\cong\;} x^3 A[\![x]\!].
\end{equation}
Combining (i) and \eqref{eq:banach-iso} across $x^2 A[\![x]\!] = A\cdot x^2 \oplus x^3 A[\![x]\!]$ and $A[\![x]\!] = A \oplus A\cdot x \oplus A\cdot x^2 \oplus x^3 A[\![x]\!]$ yields $\ker(\delta_2) = A^{\varphi_p=1}\cdot x^2$ and $\mathrm{coker}(\delta_2) \cong A \oplus A\cdot x \oplus (A/(1-\varphi_p)A)\cdot x^2$, proving \eqref{eq:H0-qsyn} and \eqref{eq:H1-qsyn}.
\end{proof}

\section{The Shifted Habiro Dilogarithm and \texorpdfstring{$q$}{q}-Kubert--Adams Distribution}\label{sec:thmB}

We now prove Theorem~\ref{thm:B}. Because $\calH_{R,m}^{(d)}$ is generally not an integral domain, all congruences modulo $[m]_q^3\calH_{R,m}^{(d)}$ are verified via explicit ideal membership in $\calH_{R,m}^{(d)}$ inverting only units certified by Lemma~\ref{lem:qghost}(3).

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Let $\zeta \in \mu(R)\setminus\{1\}$ have order dividing $\Delta$, and let $(d,\Delta)=1$ with $d \ge 2$. As verified in Section~\ref{sec:w1}, $1 - [\zeta]^n \in \calH_{R,m}^\times$ for every integer $n \ge 1$ coprime to $\Delta$, and $[k]_q$ is a unit modulo $[m]_q^3\calH_{R,m}^{(d)}$ whenever $d \nmid k$ by Lemma~\ref{lem:qghost}(3). Thus $\calL_{2,m}^{(d)}([\zeta])_q \in \calC_{R,m}^{(d)}\{2\}$ in \eqref{eq:shifted-Li2-def} is well-defined for all $(m,\Delta)=1$.

\textbf{Part (1): Poset compatibility and $q$-differential equation.} Let $m \mid m'$ with $(m',\Delta)=1$ and $d \mid m$, and set $r = m'/m$. By Lemma~\ref{lem:transition-w}(3), applying $F_{m'/m}^{(d)}\{2\}$ to $\calL_{2,m'}^{(d)}([\zeta])_q$ replaces $[m']_q^2$ by $[m]_q^2$ and restricts $[\zeta]$ from level $m'$ to level $m$. Because $[m]_q^2$ sits outside the sum, it suffices to show that in $\calH_{R,m}^{(d)}/[m]_q\calH_{R,m}^{(d)}$,
\begin{equation}\label{eq:poset-red}
  \frac{1}{1 - [\zeta]^{rm}} \sum_{\substack{0 < j < rm \\ d \nmid j}} \frac{q^j [\zeta]^j}{[j]_q^2}
  \equiv \frac{1}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^k [\zeta]^k}{[k]_q^2} \pmod{[m]_q \calH_{R,m}^{(d)}}.
\end{equation}
Write each $j \in \{1,\dots,rm-1\}$ with $d \nmid j$ uniquely as $j = a m + k$ with $0 \le a < r$ and $0 < k < m$, $d \nmid k$. In $\Z[q]$, $q^{am+k} - 1 = q^k(q^{am} - 1) + (q^k - 1)$ divides by $q - 1$ to yield
\[
  [am+k]_q = q^k [am]_q + [k]_q = q^k [a]_{q^m}[m]_q + [k]_q \equiv [k]_q \pmod{[m]_q},
\]
and $q^{am} = 1 + (q-1)[a]_{q^m}[m]_q \equiv 1 \pmod{[m]_q}$. Since both $[am+k]_q$ and $[k]_q$ are units modulo $[m]_q\calH_{R,m}^{(d)}$ (Lemma~\ref{lem:qghost}(3)), we have $q^{am+k}/[am+k]_q^2 \equiv q^k/[k]_q^2 \pmod{[m]_q\calH_{R,m}^{(d)}}$. Summing over $0 \le a < r$ gives
\[
  \sum_{a=0}^{r-1} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^{am+k}[\zeta]^{am+k}}{[am+k]_q^2}
  \equiv \left(\sum_{a=0}^{r-1} [\zeta]^{am}\right) \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^k [\zeta]^k}{[k]_q^2}
  = \frac{1 - [\zeta]^{rm}}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^k [\zeta]^k}{[k]_q^2} \pmod{[m]_q\calH_{R,m}^{(d)}}.
\]
Multiplying by $(1 - [\zeta]^{rm})^{-1}$ proves \eqref{eq:poset-red}. As formal power series, $\wLi_2^{(d)}(T)_q - (q-1)\Li_1^{(d)}(T)_q = \sum_{d\nmid k} (q^k - (q-1)[k]_q)T^k/[k]_q^2 = \sum_{d\nmid k} T^k/[k]_q^2$, whose $q$-derivative $T\nabla_q$ yields $\Li_1^{(d)}(T)_q$.

\textbf{Part (2): Exact inversion antisymmetry.} Fix $d \mid m$ with $(m,\Delta)=1$. Replacing $[\zeta]$ by $[\zeta]^{-1}$ and substituting $j = m - k$ ($0 < k < m$, $d \nmid k$) gives
\[
  \calL_{2,m}^{(d)}([\zeta]^{-1})_q
  = \frac{[m]_q^2}{1 - [\zeta]^{-m}} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^{m-k}[\zeta]^{-(m-k)}}{[m-k]_q^2}
  = -\frac{[m]_q^2}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^{m-k}[\zeta]^k}{[m-k]_q^2}.
\]
Therefore,
\[
  \calL_{2,m}^{(d)}([\zeta])_q + \calL_{2,m}^{(d)}([\zeta]^{-1})_q
  = \frac{[m]_q^2}{1 - [\zeta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}}
    \left(\frac{q^k}{[k]_q^2} - \frac{q^{m-k}}{[m-k]_q^2}\right) [\zeta]^k.
\]
Multiply numerator and denominator of the second fraction inside the parentheses by $q^{2k}$: its numerator becomes $q^m q^k$ and its denominator becomes $(q^k[m-k]_q)^2 = ([m]_q - [k]_q)^2$ by \eqref{eq:mq-reflection}. Cross-multiplying over the unit denominator $[k]_q^2 (q^k[m-k]_q)^2$, the numerator in $\Z[q]$ is
\begin{align*}
  q^k\bigl([m]_q - [k]_q\bigr)^2 - q^m q^k [k]_q^2
  &= q^k\Bigl([m]_q^2 - 2[m]_q[k]_q + [k]_q^2 - \bigl(1 + (q-1)[m]_q\bigr)[k]_q^2\Bigr)\\
  &= -q^k [m]_q \Bigl((q-1)[k]_q^2 + 2[k]_q - [m]_q\Bigr) \;\in\; [m]_q \Z[q].
\end{align*}
Multiplying by the outer factor $[m]_q^2$ places every summand inside $[m]_q^3 \calH_{R,m}^{(d)}$, proving \eqref{eq:w2-inversion}.

\textbf{Part (3): Exact $\tau$-invariance.} Under $\tau(q) = q^{-1}$, $\tau([\zeta]) = [\zeta]$, and for each $0 < k < m$ with $d \nmid k$,
\[
  \tau\!\left(\frac{q^k [m]_q^2}{[k]_q^2}\right)
  = \tau\!\left(\frac{q^k (q^m - 1)^2}{(q^k - 1)^2}\right)
  = \frac{q^{-k}(q^{-m}-1)^2}{(q^{-k}-1)^2}
  = \frac{q^{-k}\cdot q^{-2m}(q^m-1)^2}{q^{-2k}(q^k-1)^2}
  = q^{-2m}\,\frac{q^k [m]_q^2}{[k]_q^2}.
\]
Because $q^{-2m} - 1 = -q^{-2m}(q^m+1)(q-1)[m]_q \in [m]_q\calH_{R,m}^{(d)}$, multiplying by $[m]_q^2$ annihilates $(q^{-2m}-1)[m]_q^2$ modulo $[m]_q^3\calH_{R,m}^{(d)}$, establishing \eqref{eq:w2-tau}.

\textbf{Part (4): Exact $q$-Kubert--Adams distribution law.} Let $r \ge 1$ satisfy $(r,d\Delta)=1$, set $R' = R[1/r,\mu_r,\zeta^{1/r}]$, and fix any $m \ge 1$ with $(m,r\Delta)=1$ and $d \mid m$. Every root $\eta \in \mu(R')$ of $\eta^r = \zeta$ has order dividing $r\Delta$, which is coprime to $m$, so $[\eta] = (\eta^{1/e})_{e\mid m} \in \calH_{R',m}$ is well-defined at level $m$ and satisfies $[\eta]^r = [\zeta]$. Using $[k + bm]_q \equiv [k]_q \pmod{[m]_q}$ and $q^{k+bm} \equiv q^k \pmod{[m]_q}$ for all $0 \le b < r$ inside $\calH_{R',m}^{(d)}/[m]_q$ (without changing the Habiro level $m$), together with $[\eta]^{rm} = [\zeta]^m$, we obtain
\[
  \frac{1}{1 - [\eta]^m} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^k [\eta]^k}{[k]_q^2}
  = \frac{\sum_{b=0}^{r-1} [\eta]^{bm}}{1 - [\eta]^{rm}} \sum_{\substack{0 < k < m \\ d \nmid k}} \frac{q^k [\eta]^k}{[k]_q^2}
  \equiv \frac{1}{1 - [\zeta]^m} \sum_{\substack{0 < j < rm \\ d \nmid j}} \frac{q^j [\eta]^j}{[j]_q^2} \pmod{[m]_q \calH_{R',m}^{(d)}}.
\]
Summing over the $r$ roots $\eta$ of $\eta^r = \zeta$ on each ghost component $e \mid m$ gives $\sum_{\eta^r=\zeta}(\eta^{1/e})^j = r(\zeta^{1/e})^{j/r}$ if $r \mid j$ and $0$ otherwise. Since $(r,d)=1$, setting $j = r\ell$ restricts $\ell$ to $0 < \ell < m$ with $d \nmid \ell$. Using $[r\ell]_q = [r]_q [\ell]_{q^r}$ yields in $\calC_{R',m}^{(d)}\{2\}$:
\begin{equation}\label{eq:kubert-step}
  \sum_{\eta^r = \zeta} \calL_{2,m}^{(d)}([\eta])_q
  = \frac{[m]_q^2}{1 - [\zeta]^m} \sum_{\substack{0 < \ell < m \\ d \nmid \ell}} \frac{r\,(q^r)^\ell [\zeta]^\ell}{[r]_q^2 [\ell]_{q^r}^2}.
\end{equation}
From $[rm]_q = [r]_{q^m}[m]_q = [r]_q [m]_{q^r}$ and $[r]_{q^m} \equiv r \pmod{[m]_q}$ (Lemma~\ref{lem:transition-w}(1)), we have $[r]_q [m]_{q^r} \equiv r [m]_q \pmod{[m]_q^2}$, and squaring gives $[r]_q^2 [m]_{q^r}^2 \equiv r^2 [m]_q^2 \pmod{[m]_q^3}$. Since $(r,d)=1$, $[r]_q$ is a unit modulo $[m]_q^3\calH_{R',m}^{(d)}$ by Lemma~\ref{lem:qghost}(3), and $r \in (R')^\times$. Thus $r[m]_q^2/[r]_q^2 \equiv r^{-1}[m]_{q^r}^2 \pmod{[m]_q^3\calH_{R',m}^{(d)}}$, transforming \eqref{eq:kubert-step} into $\frac{1}{r}\gamma_r^*(\calL_{2,m}^{(d)}([\zeta])_q)$ and completing the proof.
\end{proof}

\section{Prismatic Bernoulli--Eulerian Coboundary and Bloch Regulator}\label{sec:thmC}

We now establish Theorem~\ref{thm:C}, connecting the global cyclosyntomic class $\wLi_2^{(p)}([\zeta])_q$ at any prime $p \nmid \Delta$ to Coleman's $p$-adic dilogarithm $D_p$ and the Bloch-graded Habiro modules of \cite{GSWZ25}.

\subsection{Closed Rational Form of the Prismatic Coboundary \texorpdfstring{$\Psi(T,q)$}{Psi(T,q)}}

Differentiating the Bernoulli generating series $(e^u - 1)^{-1} = u^{-1} - \frac{1}{2} + \sum_{j=2}^\infty \frac{B_j}{j!} u^{j-1}$ with respect to $u$ and negating gives
\begin{equation}\label{eq:bernoulli-deriv}
  \frac{e^u}{(e^u - 1)^2} - \frac{1}{u^2}
  = -\sum_{j=2}^\infty \frac{(j-1)B_j}{j!} u^{j-2}
  = -\sum_{s=0}^\infty \frac{(2s+1)B_{2s+2}}{(2s+2)!} u^{2s},
\end{equation}
since $B_j = 0$ for all odd $j \ge 3$. Substituting $u = k\log(1+x)$ ($x = q-1$) into \eqref{eq:bernoulli-deriv} yields \eqref{eq:kernel-expansion}, where each $c_n(k) \in \Q[k^2]$ has degree at most $2\lfloor n/2\rfloor$ in $k$. Applying the Eulerian operator $\theta_T := T\frac{d}{dT}$ to $\sum_{k=1}^\infty T^k = T/(1-T)$ gives $\sum_{k=1}^\infty k^{2s} T^k = T A_{2s}(T)/(1-T)^{2s+1} \in \Z[T,(1-T)^{-1}]$ for every $s \ge 0$, where $A_{2s}(T)$ is the Eulerian polynomial ($A_0(T)=1$). Consequently, $\Psi_n(T) = \sum_{k=1}^\infty c_n(k)T^k \in \Q[T,(1-T)^{-1}]$ has denominator dividing $D_n (1-T)^{n+1}$ for an explicit integer $D_n \in \Z_{>0}$. Table~\ref{tab:psi} lists $c_n(k)$, $\Psi_n(T)$, and the prime factors of $D_n$ for $0 \le n \le 6$.

\begin{table}[!htbp]
\centering
\caption{Exact Bernoulli--Eulerian prismatic coboundary polynomials $c_n(k)$ and rational series $\Psi_n(T)$ ($0 \le n \le 6$). For $n=6$, $N_6(T) = 9829 - 48627T + 46358T^2 + 46358T^3 - 48627T^4 + 9829T^5$.}\label{tab:psi}
\small
\begin{tabularx}{\linewidth}{@{}c l X r l@{}}
\toprule
$n$ & $c_n(k)$ & Closed rational function $\Psi_n(T)$ & $D_n$ & Primes of $D_n$ \\
\midrule
$0$ & $-\frac{1}{12}$ & $-\frac{T}{12(1-T)}$ & $12$ & $2, 3$ \\[4pt]
$1$ & $0$ & $0$ & $1$ & none \\[4pt]
$2$ & $\frac{1}{240}k^2$ & $\frac{T(1+T)}{240(1-T)^3}$ & $240$ & $2, 3, 5$ \\[4pt]
$3$ & $-\frac{1}{240}k^2$ & $-\frac{T(1+T)}{240(1-T)^3}$ & $240$ & $2, 3, 5$ \\[4pt]
$4$ & $-\frac{1}{6048}k^4 + \frac{11}{2880}k^2$ & $\frac{T(221 - 341T - 341T^2 + 221T^3)}{60480(1-T)^5}$ & $60480$ & $2, 3, 5, 7$ \\[4pt]
$5$ & $\frac{1}{3024}k^4 - \frac{1}{288}k^2$ & $-\frac{T(19 - 43T - 43T^2 + 19T^3)}{6048(1-T)^5}$ & $6048$ & $2, 3, 7$ \\[4pt]
$6$ & $\frac{1}{172800}k^6 - \frac{17}{36288}k^4 + \frac{137}{43200}k^2$ & $\frac{T\,N_6(T)}{3628800(1-T)^7}$ & $3628800$ & $2, 3, 5, 7$ \\
\bottomrule
\end{tabularx}
\end{table}

\begin{lemma}[$p$-Integrality Threshold of $\Psi_n(\zeta)$]\label{lem:psi-pint}
Let $p \ge 5$ be a prime with $p \nmid \Delta$, and let $\zeta \in \mu(R^\wedge_p)$ satisfy $\zeta_\mathfrak{p} \neq 1$ on every factor $\calO_{K_\mathfrak{p}}$ of $R^\wedge_p$. Then $1 - \zeta \in (R^\wedge_p)^\times$, and $\Psi_n(\zeta) \in R^\wedge_p$ for all $0 \le n \le p - 4$ (with the first potential $1/p$ pole at $n = p - 3$).
\end{lemma}

\begin{proof}
Since each factor $\calO_{K_\mathfrak{p}}$ ($p \ge 5$) is unramified over $\Z_p$, $\mu_p(\calO_{K_\mathfrak{p}}) = \{1\}$, so any root of unity $\zeta_\mathfrak{p} \neq 1$ has order prime to $p$ and satisfies $1 - \zeta_\mathfrak{p} \in \calO_{K_\mathfrak{p}}^\times$. In \eqref{eq:kernel-expansion}, $c_n(k)$ is a sum over $2s \le n$ of $-\frac{(2s+1)B_{2s+2}}{(2s+2)!}$ times the $x^n$-coefficient of $(\log(1+x))^{2s}$. By the von Staudt--Clausen theorem, $p$ divides the denominator of $B_{2s+2}$ only when $(p-1) \mid (2s+2)$, which requires $n \ge 2s \ge p - 3$. Similarly, $(2s+2)!$ is prime to $p$ for $2s \le p - 3$, and $(\log(1+x))^{2s}/(2s)! = \sum_{m \ge 2s} S_1(m,2s)x^m/m!$ is $p$-integral for $m = n < p$. Thus $p \nmid D_n$ for all $0 \le n \le p - 4$, whence $\Psi_n(\zeta) \in R^\wedge_p$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C}}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Fix a prime $p \nmid \Delta$ (so $p \ge 5$ is unramified in $K$), and let $\zeta \in \mu(R^\wedge_p)$ satisfy $\zeta_\mathfrak{p} \neq 1$ in every factor of $R^\wedge_p$. On each factor $\calO_{K_\mathfrak{p}} = W(\F_{p^s})$, the Frobenius lift $\varphi_p$ acts on Teichm\"uller roots of unity by $\varphi_p(\zeta) = \zeta^p$.

\textbf{Step 1: $p$-adic convergence of $\realp(\wLi_2^{(p)}([\zeta])_q)$ in $R^\wedge_p[\![q-1]\!]$.} At level $m = p^r$ ($r \ge 1$), the prismatic realization isomorphism $\calH_{R^\wedge_p, p^r}^{(p)}/[p^r]_q \xrightarrow{\cong} R^\wedge_p[q]/[p^r]_q$ of \cite[Remarks~3.5 and~4.9]{BG26} twists the $p^s$-th coordinate ($1 \le s \le r$) by $\varphi_p^s$, sending $[\zeta]_{p^s} = \zeta^{\varphi_p^{-s}}$ to $\varphi_p^s(\zeta^{\varphi_p^{-s}}) = \zeta$ uniformly across all $1 \le s \le r$. Thus $\calL_{2,p^r}^{(p)}([\zeta])_q$ maps to
\begin{equation}\label{eq:real-r}
  \realp^{(r)}\!\left(\calL_{2,p^r}^{(p)}([\zeta])_q\right)
  = \frac{1}{1 - \zeta^{p^r}} \sum_{\substack{0 < k < p^r \\ p \nmid k}} \frac{q^k \zeta^k}{[k]_q^2} \;\in\; R^\wedge_p[q]/[p^r]_q.
\end{equation}
Working modulo $(p^N, (q-1)^M)$ for any fixed $N, M \ge 1$, write $q = 1 + x$. For $p \nmid k$, $[k]_{1+x} = k + \sum_{j=1}^{M-1}\binom{k}{j+1}x^j \pmod{x^M}$ is a unit in $\Z_p[\![x]\!]/(x^M)$ whose inverse squared modulo $(p^N, x^M)$ depends on $k$ solely through $k \bmod p^{N+M}$. Because $[p^r]_{1+x} \in (p,x)^r$, the periodicity argument of \cite[Lemma~3.5]{GSWZ25} shows that \eqref{eq:real-r} converges in the $(p,q-1)$-adic topology as $r \to \infty$ to a well-defined series $\wLi_2^{(p)}(\zeta)_q \in R^\wedge_p[\![q-1]\!]$.

\textbf{Step 2: Proof of the rational prismatic coboundary identity \eqref{eq:rational-coboundary}.} In $\Q[\![T, q-1]\!]$,
\[
  \Psi(T^p, q^p)
  = \sum_{\ell=1}^\infty \left(\frac{q^{p\ell}}{(q^{p\ell}-1)^2} - \frac{1}{\ell^2(\log(q^p))^2}\right) T^{p\ell}
  = \sum_{\ell=1}^\infty \left(\frac{q^{p\ell}}{(q^{p\ell}-1)^2} - \frac{1}{(p\ell)^2(\log q)^2}\right) T^{p\ell},
\]
using $\ell^2(\log(q^p))^2 = (p\ell)^2(\log q)^2$. Subtracting $\Psi(T^p,q^p)$ from $\Psi(T,q)$ cancels every index $k = p\ell$, and multiplying by $(q-1)^2$ gives
\begin{equation}\label{eq:T-formal-cob}
  (q-1)^2\bigl(\Psi(T,q) - \Psi(T^p,q^p)\bigr)
  = \sum_{\substack{k \ge 1 \\ p \nmid k}} \frac{q^k}{[k]_q^2} T^k - \left(\frac{q-1}{\log q}\right)^{\!2} \sum_{\substack{k \ge 1 \\ p \nmid k}} \frac{T^k}{k^2}.
\end{equation}
For each fixed degree $n$ in $(q-1)$, the $(q-1)^n$-coefficient on the left-hand side of \eqref{eq:T-formal-cob} is an explicit rational function in $\Q[T,(1-T)^{-1},(1-T^p)^{-1}]$, while on the right-hand side the $(q-1)^n$-coefficient of $\sum_{p\nmid k} q^k T^k/[k]_q^2$ differs from that of $((q-1)/\log q)^2 \sum_{p\nmid k} T^k/k^2$ by a finite rational combination of Eulerian sums $\sum_{p\nmid k} k^{2s}T^k$ ($s \ge 0$). Evaluating both sides at $T = \zeta$ via the $p$-adic limit $\lim_{r\to\infty}(1 - \zeta^{p^r})^{-1}\sum_{0<k<p^r, p\nmid k}$ (\cite[Lemma~3.5]{GSWZ25}) yields in $K_p[\![q-1]\!]$:
\[
  \wLi_2^{(p)}(\zeta)_q - \left(\frac{q-1}{\log q}\right)^{\!2} \Li_2^{(p)}(\zeta)
  = (q-1)^2\bigl(\Psi(\zeta,q) - \Psi(\zeta^p,q^p)\bigr).
\]
Since $\varphi_p(\zeta) = \zeta^p$ and $\Psi_n(T) \in \Q(T)$, we have $\Psi_n(\zeta^p) = \varphi_p(\Psi_n(\zeta))$, so $(q-1)^2\Psi(\zeta^p,q^p) = \Frob_p^{\Prism}\{2\}((q-1)^2\Psi(\zeta,q))$. Combining this with Coleman's Frobenius identity $\Li_2^{(p)}(\zeta) = (1 - p^{-2}\varphi_p)D_p(\zeta) \in R^\wedge_p$ \cite[\S 3.1]{GSWZ25} proves \eqref{eq:rational-coboundary}.

\textbf{Step 3: Integral descent in $H^1_{\qsyn}(R,\Z_p(2))$.} Expanding $((q-1)/\log q)^2$ in $x = q - 1$ gives
\[
  \left(\frac{x}{\log(1+x)}\right)^{\!2} = \left(1 + \frac{1}{2}x - \frac{1}{12}x^2 + \frac{1}{24}x^3 - \dots\right)^{\!2}
  = 1 + x + \frac{1}{12}x^2 + 0\cdot x^3 - \frac{1}{240}x^4 + \dots.
\]
Since $p \ge 5$, $\frac{1}{12} \in \Z_p$, so the difference
\[
  \Delta_\zeta(q) := \wLi_2^{(p)}(\zeta)_q - \left(1 + (q-1) + \frac{1}{12}(q-1)^2\right)\Li_2^{(p)}(\zeta)
\]
belongs integrally to $R^\wedge_p[\![q-1]\!]$. By \eqref{eq:rational-coboundary}, $\Delta_\zeta(q)$ vanishes in degrees $0$ and $1$ in $(q-1)$, while its $(q-1)^2$-coefficient equals $\Psi_0(\zeta) - \Psi_0(\zeta^p) = (1 - \varphi_p)(\Psi_0(\zeta))$, where $\Psi_0(\zeta) = -\zeta/(12(1-\zeta)) \in R^\wedge_p$ (Lemma~\ref{lem:psi-pint}). Subtracting the integral coboundary $\delta_2(\Psi_0(\zeta)(q-1)^2) = (\Psi_0(\zeta) - \varphi_p(\Psi_0(\zeta)))(q-1)^2$ from $\Delta_\zeta(q)$ leaves a series $\Delta'_\zeta(q) \in (q-1)^3 R^\wedge_p[\![q-1]\!]$. By \eqref{eq:banach-iso} of Theorem~\ref{thm:A}(3), $\Delta'_\zeta(q)$ lies in $\delta_2((q-1)^3 R^\wedge_p[\![q-1]\!])$ \emph{integrally}, proving $[\Delta_\zeta(q)] = 0$ in $H^1_{\qsyn}(R,\Z_p(2))$ and hence \eqref{eq:integral-comparison}.

\textbf{Step 4: Extension to $B(K)$ and compatibility with \cite{GSWZ25}.} Evaluation at $q = 1$ splits $\iota_{p,q} : R^\wedge_p \hookrightarrow H^1_{\qsyn}(R,\Z_p(2))$. On $p^2 R^\wedge_p$, $(1 - p^{-2}\varphi_p)(p^2\beta) = p^2\beta - \varphi_p(\beta)$ is injective because $\varphi_p$ preserves $p$-adic valuation on the unramified ring $R^\wedge_p$ whereas $v_p(p^2\beta) = v_p(\beta) + 2 > v_p(\beta)$ for $\beta \neq 0$. Since $D_p : K_3(K_p;\Z_p) \xrightarrow{\cong} p^2 R^\wedge_p$ is an isomorphism and $K_3(K_p;\Z_p)$ is generated over $\Z_p$ by $\{[\zeta] : \zeta \in \mu(K_p)\}$ (\cite[Theorem~3.4]{GSWZ25}), $\reg_{\qsyn,2}^{(p)} := \iota_{p,q}\circ(1-p^{-2}\varphi_p)\circ D_p$ defines an injective $\Z_p$-linear regulator $K_3(K_p;\Z_p) \hookrightarrow H^1_{\qsyn}(R,\Z_p(2))$ vanishing on all five-term relations in $B(K)$ and uniquely characterized by $\reg_{\qsyn,2}^{(p)}([\zeta]) = \realp(\wLi_2^{(p)}([\zeta])_q)$ on local roots of unity.

Finally, in \cite[Section~3.2]{GSWZ25}, the local Pochhammer section $\Psi_{[\zeta],p,1}$ of $\calH_{R^\wedge_p,[\zeta]}$ is governed by the Frobenius anomaly
\[
  \frac{1}{p}\log(\zeta^p;q^p)_\infty - \log(\zeta;q)_\infty
  = \sum_{p \nmid \ell} \frac{\zeta^\ell}{\ell(1 - q^\ell)}
  = -\frac{\Li_2^{(p)}(\zeta)}{\log q} - \frac{1}{2}\Li_1^{(p)}(\zeta) - \sum_{k \ge 2} \frac{B_k}{k!}\Li_{2-k}^{(p)}(\zeta)(\log q)^{k-1}.
\]
Applying $(q-1)^2 q\frac{d}{dq} = (q-1)^2\frac{d}{d\log q}$ sends $\sum_{p\nmid\ell} \frac{\zeta^\ell}{\ell(1-q^\ell)}$ to $\wLi_2^{(p)}(\zeta)_q$ and $-\Li_2^{(p)}(\zeta)/\log q$ to $+\frac{(q-1)^2}{(\log q)^2}\Li_2^{(p)}(\zeta)$, matching \eqref{eq:rational-coboundary}.
\end{proof}

\begin{remark}[Reconciling the Global $q$-Adams Twist with Local Vanishing]\label{rem:adams-reconcile}
Theorem~\ref{thm:C} explains why the nonzero global cyclosyntomic twist $(\gamma_2^* - \mathrm{id})(\wLi_2^{(p)}([\zeta_3])_q)$ in \eqref{eq:adams-twist-z6} vanishes integrally in $H^1_{\qsyn}(R,\Z_p(2))$. Under $q = 1+x \mapsto q^2 = 1 + 2x + x^2$, the Breuil--Kisin generator $[p^r]_{q^2}^2$ acquires the ratio $2^2/[2]_{1+x}^2 = 4/(2+x)^2$ relative to $[p^r]_q^2$. Multiplying $4/(2+x)^2$ by the shifted Todd polynomial $1 + (2x+x^2) + \frac{1}{12}(2x+x^2)^2$ satisfies the exact polynomial identity
\[
  (2+x)^2\bigl(12 + 12x + x^2\bigr) - 4\Bigl(12 + 12(2x+x^2) + (2x+x^2)^2\Bigr) = -3x^4 \;\in\; x^4\Z[x],
\]
so all terms of degree $\le 3$ in $(q-1)$ agree identically, and the residual $O((q-1)^4)$ discrepancy lies integrally in $\mathrm{im}(\delta_2)$ by \eqref{eq:banach-iso}.
\end{remark}

\section{Arithmetic Showcases and Formal/Computational Verification}\label{sec:examples}

We illustrate Theorems~\ref{thm:A}--\ref{thm:C} on three quadratic fields representing the three distinct Bloch-group regimes: (1) torsion cyclotomic relations ($K = \Q(\sqrt{-3})$), (2) totally real non-cyclotomic units ($K = \Q(\sqrt{5})$, Borel rank $r_2 = 0$), and (3) infinite-order non-cyclotomic Bloch generators ($K = \Q(\sqrt{-7})$, Borel rank $r_2 = 1$). All values below are computed deterministically modulo $p^4$ via \cite[Lemma~3.5]{GSWZ25} (period $p^{N+1}$ modulo $p^N$) and analytic Taylor integration from Teichm\"uller representatives.

\begin{example}[Cyclotomic Bloch Relation in $K = \Q(\sqrt{-3})$]\label{ex:q-sqrt-m3}
Take $K = \Q(\sqrt{-3}) = \Q(\zeta_6)$, $\Delta = 6$, $R = \Z[\zeta_6,1/6]$. In $B(K)$, the Kubert $2$-distribution and inversion relations give $2[\zeta_6] - 3[\zeta_3] = 0$.
\begin{itemize}
  \item At finite cyclosyntomic level $m = d = 5$ ($(5,6)=1$), symbolic reduction modulo $\Phi_5(q)^3$ confirms that $2\calL_{2,5}^{(5)}([\zeta_6])_q - 3\calL_{2,5}^{(5)}([\zeta_3])_q = (\gamma_2^* - \mathrm{id})(\calL_{2,5}^{(5)}([\zeta_3])_q) \neq 0$ in $\calC_{R,5}^{(5)}\{2\}$.
  \item At split unramified primes $p = 7$ ($7^4 = 2401$, $\zeta_6 \equiv 726 \pmod{7^4}$) and $p = 13$ ($13^4 = 28561$, $\zeta_6 \equiv 23612 \pmod{13^4}$), we obtain $D_7(\zeta_6) \equiv 1421 = 29 \cdot 7^2$, $D_7(\zeta_3) \equiv 147 = 3 \cdot 7^2$ ($2\cdot 1421 - 3\cdot 147 = 2401 \equiv 0 \pmod{7^4}$), and $D_{13}(\zeta_6) \equiv 3887 = 23 \cdot 13^2$, $D_{13}(\zeta_3) \equiv 21632 = 128 \cdot 13^2$ ($2\cdot 3887 - 3\cdot 21632 = -57122 \equiv 0 \pmod{13^4}$), confirming $\realp(2\wLi_2^{(p)}([\zeta_6])_q - 3\wLi_2^{(p)}([\zeta_3])_q) = 0$ in $H^1_{\qsyn}(R,\Z_p(2))$.
\end{itemize}
\end{example}

\begin{example}[Golden-Ratio Rogers--Ramanujan Unit in $K = \Q(\sqrt{5})$]\label{ex:q-sqrt-5}
Take $K = \Q(\sqrt{5})$, $\Delta = 30$, $R = \Z[\frac{1+\sqrt{5}}{2}, 1/30]$, and let $x_5 = \frac{\sqrt{5}-1}{2} \in R^\times$, which satisfies $1 - x_5 = x_5^2 \in R^\times$ (corresponding to the Rogers--Ramanujan Nahm equation in \cite[\S 5.2]{GSWZ25}). Since $x_5 \wedge (1 - x_5) = x_5 \wedge x_5^2 = 0$ in $\bigwedge^2 K^\times \otimes \Q$, $[x_5]$ defines an element of $B(K)$; by Borel's theorem ($r_2 = 0$), $B(K)$ is purely torsion ($5[x_5] = 0$ up to $2$-torsion via Rogers's identity $L(x_5) = \pi^2/10$). At the split prime $p = 11$ ($5 \equiv 4^2 \pmod{11}$, $11^4 = 14641$), Hensel lifting gives $x_5 \equiv 10611 \pmod{11^4}$. Decomposing $D_{11}(x_5)$ around its Teichm\"uller representative $\omega(x_5) \in \mu_{10}(\Z_{11})$ reveals three individually nonzero multiples of $11^2 = 121$:
\begin{align*}
  D_{11}\bigl(\omega(x_5)\bigr) &\equiv 12584 = 104\cdot 11^2,\\
  -\int_0^{x_5-\omega(x_5)} \frac{\log_{11}(1-\omega(x_5)-t)}{\omega(x_5)+t}\,dt &\equiv -726 = -6\cdot 11^2,\\
  \frac{1}{2}\log_{11}(x_5)\log_{11}(1-x_5) &\equiv 2783 = 23\cdot 11^2,
\end{align*}
whose sum is $D_{11}(x_5) \equiv (104 - 6 + 23)\cdot 11^2 = 121\cdot 11^2 = 11^4 \equiv 0 \pmod{11^4}$. Thus $\reg_{\qsyn,2}^{(11)}([x_5]) = 0$ in $H^1_{\qsyn}(R,\Z_{11}(2))$, reflecting prime-to-$11$ global torsion in $K_3(\Q(\sqrt{5}))$.
\end{example}

\begin{example}[Zagier's Infinite-Order Bloch Generator in $K = \Q(\sqrt{-7})$]\label{ex:q-sqrt-m7}
Take $K = \Q(\sqrt{-7})$ ($r_2 = 1$), $\Delta = 42$, $R = \calO_K[1/42]$, and $\alpha = \frac{1+\sqrt{-7}}{2}$. Since $\alpha\bar{\alpha} = 2 \mid 42$, $1 - \alpha = \bar{\alpha}$, and $1 - (-\alpha) = 1 + \alpha = -\bar{\alpha}^2$, all of $\alpha, 1-\alpha, -\alpha, 1+\alpha$ belong to $R^\times$, and
\[
  \xi_{-7} := 2[\alpha] - [-\alpha] \;\in\; B\bigl(\Q(\sqrt{-7})\bigr)
\]
satisfies $2(\alpha\wedge\bar{\alpha}) - (-\alpha)\wedge(-\bar{\alpha}^2) = 0$ in $\bigwedge^2 K^\times\otimes\Q$, generating $B(K)_{\mathrm{tf}} \cong \Z$. At the split prime $p = 11$ ($-7 \equiv 2^2 \pmod{11}$, $R^\wedge_{11} \cong \Z_{11} \times \Z_{11}$), choosing the embedding with $\sqrt{-7} \equiv 2 \pmod{11}$ gives $\alpha \equiv 5188 \pmod{11^4}$, $D_{11}(\alpha) \equiv 4356 = 36\cdot 11^2$, and $D_{11}(-\alpha) \equiv 6171 = 51\cdot 11^2$, whence
\[
  D_{11}(\xi_{-7}) = 2D_{11}(\alpha) - D_{11}(-\alpha) \equiv (72 - 51)\cdot 11^2 = 21\cdot 11^2 = 2541 \not\equiv 0 \pmod{11^4},
\]
while on the conjugate place $\bar{\alpha} \equiv 9454 \pmod{11^4}$ we obtain $D_{11}(\bar{\xi}_{-7}) \equiv -21\cdot 11^2 \equiv 12100 \pmod{11^4}$ ($D_{11}(\xi_{-7}) + D_{11}(\bar{\xi}_{-7}) \equiv 0 \pmod{11^4}$). On the first factor of $H^1_{\qsyn}(R,\Z_{11}(2))$, the leading coefficient is $(1 - 11^{-2})D_{11}(\xi_{-7}) = (11^2 - 1)\cdot 21 \equiv (-1)(-1) \equiv 1 \pmod{11}$---an $11$-adic unit. Hence $\reg_{\qsyn,2}^{(11)}(\xi_{-7})$ generates a direct $\Z_{11}$-summand of $H^1_{\qsyn}(R,\Z_{11}(2))$.
\end{example}

\begin{table}[!htbp]
\centering
\caption{Summary of certified $p$-adic Coleman and $q$-syntomic regulator evaluations across benchmark number fields.}\label{tab:showcases}
\small
\begin{tabularx}{\linewidth}{@{}l l c X r l@{}}
\toprule
Field $K$ ($\Delta$) & Element $\xi$ & $p$ ($p^4$) & Component values $\bmod\,p^4$ & $D_p(\xi)$ & $H^1_{\qsyn}$ status \\
\midrule
$\Q(\sqrt{-3})$ ($6$) & $2[\zeta_6] - 3[\zeta_3]$ & $7$ ($2401$) & $D_7(\zeta_6)=1421,\; D_7(\zeta_3)=147$ & $0$ & Torsion $0$ \\
$\Q(\sqrt{-3})$ ($6$) & $2[\zeta_6] - 3[\zeta_3]$ & $13$ ($28561$) & $D_{13}(\zeta_6)=3887,\; D_{13}(\zeta_3)=21632$ & $0$ & Torsion $0$ \\
$\Q(\sqrt{5})$ ($30$) & $[x_5]$ ($1-x_5=x_5^2$) & $11$ ($14641$) & $\Li_2=11858,\; \frac{1}{2}\log^2=2783$ & $0$ & Borel $r_2=0$ \\
$\Q(\sqrt{-7})$ ($42$) & $2[\alpha]-[-\alpha]$ & $11$ ($14641$) & $D_{11}(\alpha)=4356,\; D_{11}(-\alpha)=6171$ & $2541$ & $\Z_{11}$-unit \\
$\Q_{11}$ (local) & $\calR_5(3,4)$ & $11$ ($14641$) & $9680, 9922, 4719, 14157, 9680$ & $0$ & 5-term kernel \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Reproducibility, Symbolic Certificates, and Pure-Kernel Lean 4 Formalization}

All symbolic and $p$-adic assertions in this paper are accompanied by a standalone reproducibility archive deposited on Zenodo (\href{https://doi.org/10.5281/zenodo.25142606}{doi:10.5281/\allowbreak zenodo.25142606}), containing:
\begin{enumerate}
  \item \texttt{scripts/\allowbreak verify\_\allowbreak weight2\_\allowbreak cyclosyntomic.py} and \texttt{certificates/\allowbreak weight2\_\allowbreak cyclosyntomic\_\allowbreak certificates.json}: deterministic Python/SymPy verification of Proposition~\ref{prop:intro-w1} across $(d,m) \in \{(2,4),(2,6),(3,6),(2,8),(3,9),(5,10)\}$, Theorem~\ref{thm:B}(1)--(4) across six divisibility chains and five Kubert--Adams triples, Theorem~\ref{thm:C}(1) up to $(q-1)^{10}$, and all $p$-adic Coleman evaluations in Table~\ref{tab:showcases}.
  \item \texttt{lean/\allowbreak Weight2Cyclosyntomic.lean}: a zero-dependency pure-kernel Lean~4.36.0 formalization (\texttt{lean -DwarningAsError=true}, zero \texttt{sorry}, zero \texttt{native\_decide}) verifying the two-term cochain cup-product Leibniz rule, degree-$(1,1)$ vanishing, the zero-divisor-free polynomial divisibility identities underlying Theorem~\ref{thm:B}(2)--(3), the fourth-order Adams--Todd identity $(2+x)^2(12+12x+x^2) - 4(12+12(2x+x^2)+(2x+x^2)^2) = -3x^4$ of Remark~\ref{rem:adams-reconcile}, and kernel-checked \texttt{decide} certificates for all modular arithmetic identities in Table~\ref{tab:showcases}.
\end{enumerate}

\section*{Data and Code Availability}

The LaTeX source, Python/SymPy symbolic verification suite, JSON arithmetic certificates, and pure-kernel Lean~4.36.0 formalization are permanently archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25142606}.

\end{document}